\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{enumitem,fancyhdr}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=teal!65!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdfauthor={David Ganz},pdftitle={Matrix Triples with All Pencils Fixed: Universal Schemes and Infinitesimal Restrictions},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Mat}{Mat}

\DeclareMathOperator{\Spec}{Spec}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Aff}{\mathbb A}
\setlist{itemsep=2pt,topsep=5pt}
\allowdisplaybreaks[2]

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\diag}{diag}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Proj}{\mathbb P}
\newcommand{\model}{\mathcal M}
\newcommand{\Bord}{\mathcal B}
\newcommand{\Cact}{\mathcal C}
\newcommand{\alg}{\mathcal A}
\newcommand{\eps}{\varepsilon}
\title{\vspace{-1.8em}Matrix Triples with All Pencils Fixed\\[2pt]
\large Universal Schemes and Infinitesimal Restrictions}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle\vspace{-1.4em}
\begin{abstract}
Over any field we construct affine-linear families of square matrix triples for which every two-dimensional restriction in the coefficient space is strictly equivalent to the corresponding restriction of a fixed triple. The changes of basis are polynomial in the parameters, have determinant one and can depend on the plane. Nevertheless, any prescribed finite chain of closed subschemes of affine space occurs as the inverse images of nested orbit closures, all smooth along the intersections.

We prove an infinitesimal version. For any $q\ge1$, all deformations of constant planes modulo an ideal whose $q$th power vanishes still give equivalent pencils. At each successive thickness one more prescribed equation becomes detectable. A single moving plane over the truncated polynomial rings detects the whole chain, functorially over arbitrary parameter algebras.

For outputs of a branching program of size $s$ the matrix size is $O(s+q)$. The last scheme is also the section of both reduced cones of minimal border rank and minimal border cactus rank. It represents the incidence functor of minimal spanning Segre schemes, whose abstract family is constant and nonreduced.
\end{abstract}
\noindent\small\textbf{Keywords.} Matrix pencils, strict equivalence, orbit closures, tensor border rank, infinitesimal deformations, finite schemes.\normalsize
\tableofcontents

\clearpage
\section{The restriction problem}

Let $K$ be a field and let $A,B,C$ be square matrices of the same size. One way to study the triple is to examine the linear matrix
\[
                  aA+dB+cC
\]
on each plane through the origin in $K^3$. Suppose that two triples yield equivalent pencils on every plane, with the plane and its coordinates held fixed. What data about the triples could these comparisons miss?

Even the orbits of the triples can differ. A stronger phenomenon concerns their scheme structure. In the construction below the inverse images of a chain of smooth pieces of orbit closures can carry arbitrary equations, including arbitrary nilpotents. All pencils on ordinary planes agree, plane by plane, with those of one model. There is no requirement of a single pair of base changes working for all planes. We show precisely how the missing equations can be recovered by letting a plane move infinitesimally.

\subsection{Conventions}

Write $\mathcal T_r=\Mat_r^3$ over $K$. We use the action
\[
 (U,V)\cdot(A,B,C)=(UAV^{-1},UBV^{-1},UCV^{-1}),
 \qquad U,V\in\GL_r.
\]
In particular the slice labels are fixed. By an orbit closure of a $K$-triple we mean the reduced closure of the algebraic group orbit. Equivalently one can take the kernel of the pullback on coordinate rings by the orbit map. This kernel commutes with field extension, and after extension the image ring is still a subring of the coordinate ring of the group. Over a finite field this convention uses the geometric orbit.

A \emph{plane} over a commutative $K$-algebra $R$ is a locally free direct summand of rank two of the free coefficient module $R^3$. Restricting a triple gives a linear map from that plane to $\Mat_r(R)$. Two such restrictions are \emph{strictly equivalent} if left and right multiplication by invertible matrices over $R$ identifies the two maps. Thus the matrices are independent of the point on the plane. They may depend on the plane itself.

For a triple $T$ over $R$ and a fixed model $\model$ over $K$, say they \emph{agree through thickness $p$} if the following holds.
\begin{itemize}
\item Take any commutative $R$-algebra $D'$, any ideal $I\subset D'$ with $I^p=0$, and any plane over $D'$ that reduces modulo $I$ to a constant plane. Here a constant plane is the scalar extension of one over a field extension $K'/K$ acting on $D'$.
\item On that plane the restrictions of $T$ and $\model$ are strictly equivalent over $D'$.
\end{itemize}
We use $p\ge1$. Thus thickness one allows just constant planes, including all field extensions. Thickness two includes the dual numbers. The definition allows ideals with several generators. In the positive assertions below the two multipliers can always be chosen in $\SL_r$.

\subsection{Main theorem}

Let $f_1,\ldots,f_b\in K[x_1,\ldots,x_n]$, where $b\ge1$. Set
\[
 J_j=(f_1,\ldots,f_j),\quad J_0=0,\qquad
 Z_j=\Spec K[x_1,\ldots,x_n]/J_j.
\]
An algebraic branching program is an acyclic directed graph with affine-linear edge labels, a source and an ordered list of output vertices, allowing repetitions. Each output is the sum of the products of labels on paths from the source, with the empty product equal to one. Its size $s$ counts vertices, edges, input variables, written label terms and the output list. This includes unused input variables.

\begin{theorem}[Pencils and flags of schemes]\label{thm:flag}
Suppose the polynomials are given by such a program. For each integer $q\ge1$ there are an affine-linear closed embedding
$\Phi:\Aff^n_K\hookrightarrow\mathcal T_r$ with $r=O(s+q)$, a triple $\model$ over $K$ and nested orbit closures
\[
                        W_0\supset W_1\supset\cdots\supset W_b
\]
with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The first slice of $\Phi$ is upper unitriangular, the third is constant, and the determinant of the ternary linear matrix is independent of the parameters. Every geometric member is concise, meaning that all three flattenings have full rank.
\item The family meets at most $b+1$ geometric orbits. For every $j$ we have $\Phi^{-1}(W_j)=Z_j$ scheme-theoretically. Each $W_j$ is smooth at every point of its intersection with the family.
\item For every commutative $K$-algebra $R$, every $x\in R^n$ and every $0\le j\le b$ the following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $x\in Z_j(R)$.
\item $\Phi(x)$ and $\model$ agree through thickness $q+j$.
\item Their pencils on the single plane
\begin{equation}\label{eq:detector}
         a+d=\eps d\quad\text{over}\quad R[\eps]/(\eps^{q+j})
\end{equation}
are strictly equivalent.
\end{enumerate}
In \textup{(b)} and \textup{(c)} the same equivalences hold if both multipliers are required to have determinant one.
\end{enumerate}
\end{theorem}

In particular all ordinary pencils are fixed even when the system has no solution over $K$. Take $R=K[x_1,\ldots,x_n]$ and the universal input in part (iii) with $j=0$. The multipliers are then polynomial in the parameters. Every smaller linear subspace over a field lies in a plane, so the same conclusion holds for all proper restrictions.

\begin{corollary}\label{cor:chains}
Every finite descending chain of closed subschemes of $\Aff^n_K$ occurs, in order, among the inverse images in Theorem~\ref{thm:flag}. One may prescribe any lower bound on the thickness through which all pencils agree.
\end{corollary}
\begin{proof}
Choose finite generating lists for the increasing ideals and concatenate them. At each list endpoint the prefix ideal is the desired one. Empty lists can be replaced by zero outputs. Each polynomial has a finite branching program by using paths for its monomials. The programs can share a new common source.
\end{proof}

\begin{remark}
For a single scheme given by a division-free circuit, introduce a variable for each gate and impose its defining equation, then impose the output equations. Elimination in gate order gives an isomorphism of coordinate rings. For binary gates the new equations admit a branching program of linear size in the circuit description, counting wires and inputs. This observation changes the affine embedding. The original-variable bound in Theorem~\ref{thm:flag} uses a branching program.
\end{remark}

\begin{example}\label{ex:double}
Take $q=2$ and $(f_1,f_2)=(x^2,x)$. All constant and first-order pencils agree. The test \eqref{eq:detector} at thickness three imposes $x^2=0$, and at thickness four it imposes $x=0$. The last two conditions agree over fields. Taking $x$ to be the class of $u$ in $K[u]/(u^2)$ separates them. Here the nilpotent parameter $u$ and the motion parameter $\eps$ are independent.
\end{example}

\subsection{Tensor consequences}

We use affine cones over the Segre embedding of
$\Proj^2\times\Proj^{r-1}\times\Proj^{r-1}$. The ordinary border rank cone $\Bord_s$ is the reduced geometric closure of sums of at most $s$ simple tensors. The border cactus rank cone $\Cact_s$ is the reduced geometric closure of the union of the affine spans of finite Segre schemes of length at most $s$. These definitions are geometric, taken over an algebraic closure. The chart used below has equations over $K$. Cactus rank itself uses an actual spanning scheme, without taking a closure. All ranks in the next theorem are geometric.

\begin{theorem}[The terminal scheme]\label{thm:terminal}
For the same $\Phi$, the two inverse images $\Phi^{-1}(\Bord_r)$ and $\Phi^{-1}(\Cact_r)$ equal $Z_b$ after scalar extension, with their full scheme structures. Both cones are smooth along these intersections. The ordinary border rank, border cactus rank and cactus rank all equal $r$ on $Z_b$ and $r+1$ off $Z_b$.

The functor of pairs consisting of a parameter and a finite locally free embedded Segre scheme of length $r$ spanning its tensor, as defined in Section~\ref{sec:span}, is represented by $Z_b$ over $K$. Its universal finite scheme, viewed abstractly over $Z_b$, is the product with a fixed nonreduced scheme.
\end{theorem}

The last assertion concerns nonreduced fibers whenever the base is nonempty. Ordinary tensor rank exceeds $r$ even on the solution set of this construction.

\subsection{Prior work and comparison}

A matrix triple with fixed labels is a representation of the three-arrow Kronecker quiver. On the open set where one slice is invertible the problem reduces to simultaneous similarity of pairs, a basic classification problem in the sense of Belitskii and Sergeichuk~\cite{BS}. Related wildness results for congruence of symmetric and skew-symmetric triples appear in~\cite{BLS}. Restriction of Kronecker representations to smaller arrow spaces is also used in studying uniform Steiner bundles~\cite{Bissinger}. Here the restriction on a plane is compared with the \emph{same} plane of a model. Its type can vary as the plane varies.

Our block equations belong to the theory of Roth's removal rules~\cite{Roth}. Gustafson~\cite{Gustafson} treated arbitrary commutative rings by reduction to finite length. Systems of coupled matrix equations are studied in~\cite{DFKS}. We include a simultaneous removal argument following the finite-length method. The extra step for this problem is to compute the obstruction to removal over an infinitesimal neighborhood of a plane.

Universality for quiver Grassmannians and moduli spaces is discussed by Reineke~\cite{Reineke} and Hille~\cite{Hille}. In our realization the singularities of the prescribed schemes arise entirely from taking a linear section. The ambient orbit closures are smooth where the section meets them. In a different direction, exact tensor rank can encode existential polynomial systems~\cite{Shitov,SS}. Our construction tests the defining ideals of geometric orbit closures over rings.

The rank calculation starts from the commutation equations of Strassen~\cite{Strassen}. For perspectives on commuting matrices and minimal border rank see Friedland~\cite{Friedland}, Landsberg and Micha{\l}ek~\cite{Abelian}, Koiran~\cite{Koiran} and Jelisiejew, Landsberg and Pal~\cite{JLP}. Landsberg and Manivel~\cite{LM} study secant ideals of Segre varieties. Gerstenhaber's work~\cite{Gerstenhaber} addresses the full commuting variety. Our use of a cyclic matrix permits a local proof over arbitrary fields. The incidence statement concerns actual spanning schemes of minimal length. For the distinct limiting constructions of border apolarity and cactus decompositions see~\cite{BBH,BBC}.

Earlier linear sections in tensor border rank include the unit tensor orbit closure and five-slice constructions~\cite{GanzUnit,GanzFive}. In~\cite{GanzThree} a single output ideal is realized on the two minimal cones by a three-slice family with two possible orbits and two constant slices. Symmetric sections with different nilpotent structures occur in~\cite{GanzEqual}. We retain three slices and allow two of them to vary. The new features here are the simultaneous realization of a flag, the strict equivalences on all ordinary planes, and the exact thickness at which each equation becomes visible. The proofs below are independent of the earlier constructions.

\section{A polynomial normal form}\label{sec:form}

Put $m=q+b$. Use consecutive blocks $S,U,T$ of sizes $m,u,m$. We write $e$ for the first column of the standard basis in $S$, and $N=N_m$ for the matrix with ones immediately above the diagonal and all other entries zero. Thus $Ne=0$. Write
\[
 D_S=N,\qquad D_T=I_m+N,\qquad D=\diag(D_S,D_U,D_T),
\]
where $D_U$ is a companion matrix of $z^u-z+1$ with $u\ge2$. The three characteristic polynomials are pairwise coprime, since $z^u-z+1$ is one at both zero and one. This includes characteristic two. Each block is cyclic, so by the Chinese remainder theorem $D$ is cyclic with characteristic polynomial
\begin{equation}\label{eq:chi}
 \chi(z)=z^m(z^u-z+1)(z-1)^m.
\end{equation}
Let $P=\diag(I_m,0,0)$. In particular $P$ is a polynomial in $D$ by the same theorem. The model triple is $\model=(I_r,D,P)$, where $r=2m+u$.

\subsection{Encoding the polynomials}

Place the graph in block $U$ in topological order. Join the first vertex of $S$ by one edge labelled $1$ to the old source. All other vertices of $S$ and all vertices of $T$ are isolated. In $U$ include a separate two-vertex component with one edge labelled $x_i$ for each input variable. Pad with isolated vertices if necessary to have $u\ge2$. This makes $u\le s+2n+2$.

Write $W$ for the strictly upper triangular matrix of edge labels, using rows for tails and summing parallel labels. Define
\[
 A=I_r-W,\qquad L=A^{-1}=\sum_{h=0}^{r-1}W^h,\qquad C=P.
\]
Let $H$ be supported on $U\times T$. In that block its first $q$ columns vanish and its column $q+i$ is the standard column at the $i$th output vertex of the program. Set
\[
                        B=AD+H,\qquad \Phi(x)=(A,B,C).
\]
This is affine-linear. Reading the negatives of the private entries of $A$ recovers the coordinates, proving that the embedding is closed even if the program ignores an input.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\draw[rounded corners,fill=blue!5] (0,0) rectangle (2.4,2.21);
\draw[rounded corners,fill=teal!6] (3.6,0) rectangle (9,2.21);
\draw[rounded corners,fill=blue!5] (10.2,0) rectangle (13.2,2.21);
\node at (1.2,1.81) {$S$};
\node at (6.3,1.81) {$U$};
\node at (11.7,1.81) {$T$};
\node at (1.2,.38) {$m$ vertices};
\node at (6.3,.38) {program and private edges};
\node at (11.7,.38) {$q$ initial zeros};
\node (e) at (1.2,1) {$e$};
\node (o) at (4.45,1) {source};
\node (v) at (8.12,1) {output $i$};
\node (t) at (11.7,1) {column $q+i$};
\draw[->] (e) -- node[above] {$1$} (o);
\draw[->,densely dashed] (o) -- node[above] {$f_i$} (v);
\draw[->] (v) -- node[above] {$H$} (t);
\end{tikzpicture}
\caption{The dashed arrow sums paths. The last arrow denotes the column selection in $H$, external to the graph defining $W$.}
\label{fig:path}
\end{figure}

\begin{lemma}\label{lem:normal}
Over $K[x_1,\ldots,x_n]$, determinant-one left and right operations carry $\Phi$ to
\begin{equation}\label{eq:normal}
             (I_r,D,P+E),\qquad
 E_{ST}=e g,\quad g=F D_T^{-1},\quad F=(\underbrace{0,\ldots,0}_{q},f_1,\ldots,f_b),
\end{equation}
with no other nonzero block of $E$. The first $q+j$ entries of $g$ generate $J_j$ for every $0\le j\le b$.
\end{lemma}
\begin{proof}
We have $LP=P$ because no edge enters $S$. Nonzero blocks of $LH$ can occur only at $S,T$ and $U,T$. Path multiplication gives $(LH)_{ST}=eF$ by Figure~\ref{fig:path}, including the case of an output at the original source.

For $i=S,U$ solve
\[
        D_i M_{iT}-M_{iT}D_T=-(LH)_{iT}.
\]
The linear operator has zero kernel. Indeed an intertwiner is killed on the left by the characteristic polynomial of $D_T$ evaluated at $D_i$, which is invertible. Hence the solutions are polynomial in the parameters, since the operators are defined over $K$. The solution for $i=S$ is $M_{ST}=eFD_T^{-1}$.

Complete $M$ by zeros and put $Q=I_r+M$. Then $Q^{-1}=I_r-M$. Products of any two matrices supported in these two blocks vanish, even with a block diagonal matrix inserted between them. Thus
\[
 Q^{-1}L B Q=D+LH+DM-MD=D,\qquad Q^{-1}LPQ=P+PM-MP=P+E .
\]
The operation $Z\mapsto Q^{-1}LZQ$ also takes $A$ to the identity, and both multipliers have determinant one. The change from $F$ to $g$ is upper unitriangular and preserves all prefix ideals.
\end{proof}

The identity slice gives full rank for the matrix-factor flattenings. The $T,T$ block of a zero linear combination of the normalized slices forces the first two coefficients to vanish since $m\ge2$. The third coefficient then vanishes by the $S,S$ block. Finally, in the coordinates
\[
                 (l,h,d)=(a+c,a+d,d),\qquad c=l-h+d
\]
the diagonal blocks of the normalized linear matrix are
\begin{equation}\label{eq:blocks}
 L_S=lI_m+dN,\qquad L_U=(h-d)I_u+dD_U,\qquad L_T=hI_m+dN .
\end{equation}
Its only extra block is $c e g$ in position $S,T$. The fixed determinant is $l^m h^m\det L_U$. This proves Theorem~\ref{thm:flag}(i).

\section{What a moving pencil detects}\label{sec:pencil}

We first explain why arbitrary equivalences of the restricted matrices can be tested by block shears. This is essential for the converse direction of Theorem~\ref{thm:flag}(iii).

\subsection{Simultaneous block removal}

\begin{lemma}\label{lem:roth}
Over a commutative ring $R$ let $S_i,T_i,H_i$ be matrices such that
\[
     M_i=\begin{pmatrix}S_i&H_i\\0&T_i\end{pmatrix},
       \qquad M_i^0=\begin{pmatrix}S_i&0\\0&T_i\end{pmatrix}
          \qquad(1\le i\le k)
\]
have fixed block sizes. Suppose a common pair of invertible left and right multipliers takes $M_i$ to $M_i^0$ for every $i$. Then there are matrices $V,Z$ with
\[
                          S_iV+ZT_i=H_i\qquad(1\le i\le k).
\]
Conversely these equations suffice, with determinant-one multipliers.
\end{lemma}

\begin{proof}
Use lists of maps between two modules, with morphisms the pairs of module maps commuting with each of the listed maps. The block form gives the short exact sequence of lists
\[
                      0\longrightarrow S\longrightarrow M\longrightarrow T\longrightarrow 0.
\]
The hypothesis gives $M\simeq S\oplus T$. If $R$ is Artinian, all the Hom modules below have finite length. Left exactness gives
\[
 0\longrightarrow\Hom(T,S)\longrightarrow\Hom(T,M)\longrightarrow\Hom(T,T).
\]
The length of the middle term is the sum of the lengths of the other two. Hence the identity lifts to a section. Write the domain and target maps of that section as the block columns $\binom{-V}{I}$ and $\binom{Z}{I}$, respectively. The section equations give $-S_iV+H_i=ZT_i$.

For the general case descend all entries, including those of the given equivalence and its inverse, to a finitely generated subring of $R$ over the prime ring. This subring $R_0$ is Noetherian. The obstruction is the class of $(H_i)_i$ in the finite $R_0$-module which is the cokernel of the displayed linear system. For every maximal ideal $\mathfrak m$ it vanishes modulo every positive power of $\mathfrak m$ after localization, by the Artinian case and right exactness of tensor product. The Krull intersection theorem kills the class in each localization, hence in the module itself. Extend the solution to $R$.

For the converse, multiply on the right and left by upper block unitriangular matrices with off-diagonal blocks $-V$ and $-Z$, respectively. Their cross term is zero.
\end{proof}

We will apply this to the coefficients of a pencil on a free plane. The additional $U$ block causes no difficulty. Group $S,U$ on the first side of the block decomposition and $T$ on the second. Projecting the section equations to $S$ shows that only the $S,T$ equation matters, and a solution there extends by zeros.

\subsection{The obstruction on three charts}

For this subsection write $E_0$ for any $m\times m$ matrix over $R$ in the $S,T$ position. The equations of Lemma~\ref{lem:roth} on the chosen plane take the form
\begin{equation}\label{eq:remove}
             (lI_m+dN)V+Z(hI_m+dN)=(l-h+d)E_0 .
\end{equation}
To solve them, identify the module of $m\times m$ matrices with
\[
               \mathcal L_R=R[\xi,\eta]/(\xi^m,\eta^m)
\]
by sending the matrix unit in position $(m-i,1+j)$ to $\xi^i\eta^j$ for $0\le i,j<m$. Left multiplication by $N$ becomes multiplication by $\xi$ and right multiplication by $N$ becomes multiplication by $\eta$. This is a module identification. We write $E_0,V,Z$ also for their images in the truncated polynomial ring. For the block in \eqref{eq:normal} one has
\begin{equation}\label{eq:row}
          E_0=\xi^{m-1}g(\eta),\qquad
          g(\eta)=(1+\eta)^{-1}\sum_{i=1}^b f_i\eta^{q+i-1}\pmod{\eta^m}.
\end{equation}

\begin{proposition}\label{prop:charts}
On a plane given by one of the following equations, strict equivalence with the restriction of the model is characterized by the indicated condition on $E_0$ in $\mathcal L_R$.
\begin{center}
\begin{tabular}{ll}
\toprule
Plane & Necessary and sufficient condition\\
\midrule
$d=\alpha l+\beta h$ & None\\
$l=\lambda h+\mu d$ & $E_0\in(\xi-\lambda\eta+\mu)$\\
$h=\lambda l+\mu d$ & $E_0\in(\eta-\lambda\xi+\mu)$\\
\bottomrule
\end{tabular}
\end{center}
All coefficients are allowed to lie in $R$. In each affirmative case the equivalence can be chosen to consist of two shears.
\end{proposition}

\begin{proof}
On the first plane the two coefficients on the left of \eqref{eq:remove} are
$V+\alpha(\xi V+\eta Z)$ and $Z+\beta(\xi V+\eta Z)$. The matrix of this linear system over $\mathcal L_R$ is the identity modulo the nilpotent ideal $(\xi,\eta)$, so it is invertible.

On the second plane eliminate $Z$ using the coefficient of $h$. We obtain
\[
 Z=(\lambda-1)E_0-\lambda V,\qquad
 (\xi-\lambda\eta+\mu)V=(1+\mu-(\lambda-1)\eta)E_0.
\]
In the quotient by the coefficient of $V$ the multiplier on the right is $1-\xi+\eta$, a unit. This gives the second criterion. On the third plane the coefficient of $l$ gives $V=(1-\lambda)E_0-\lambda Z$ and the remaining equation is
\[
 (\eta-\lambda\xi+\mu)Z=(1-\mu-(1-\lambda)\xi)E_0.
\]
The right multiplier is again $1-\xi+\eta$ in the indicated quotient. Lemma~\ref{lem:roth} gives both implications.
\end{proof}

\subsection{An exact test at every thickness}

\begin{theorem}\label{thm:thick}
Let $R$ be any commutative $K$-algebra and take $E_0=\xi^{m-1}g(\eta)$ for an arbitrary row polynomial $g\in R[\eta]/(\eta^m)$. For $1\le p\le m$ the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $g\in(\eta^p)$.
\item The normalized triple with error block $E_0$ agrees with the model through thickness $p$.
\item There is strict equivalence on $h=\eps d$ over $R[\eps]/(\eps^p)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Assume (i). In the definition of thickness let $D'$ and $I$ be given. On the plane obtained by reduction modulo $I$, either $l,h$ are independent coordinates, or they are dependent and at least one of them, together with $d$, gives coordinates. These choices lift to the plane over $D'$. Indeed a map of locally free modules of the same rank which is an isomorphism modulo a nilpotent ideal is an isomorphism, as is seen on determinants locally. This provides one of the three charts in Proposition~\ref{prop:charts}.

The first chart gives equivalence without hypotheses. In the two remaining cases the coefficient $\mu$ reduces to zero, so $\mu^p=0$. In the second quotient one has $\xi=\lambda\eta-\mu$, whence
\[
 E_0=(\lambda\eta-\mu)^{m-1}g(\eta)=0.
\]
In fact a summand using $i\ge p$ factors of $\mu$ vanishes. For $i<p$ the exponent of $\eta$ is at least $m-1-i+p\ge m$. In the third quotient one has $\eta=\lambda\xi-\mu$. Since $\xi^m=0$ we obtain
\[
                    E_0=\xi^{m-1}g(-\mu)=0.
\]
All these removals use determinant-one matrices. This gives (ii), which implies (iii) by taking $I=(\eps)$.

Conversely, on the plane of (iii) use the third chart with $\lambda=0$ and $\mu=\eps$. The quotient is
\[
  R[\eps,\xi,\eta]/(\eps^p,\xi^m,\eta^m,\eta+\eps)
       \simeq R[\eps,\xi]/(\eps^p,\xi^m)
\]
because $p\le m$. Thus (iii) forces $\xi^{m-1}g(-\eps)=0$. The monomials $\xi^i\eps^j$ with $0\le i<m$ and $0\le j<p$ form a free $R$-basis, even if $R$ has nilpotents. Every coefficient of $g$ of degree below $p$ therefore vanishes. This proves (i).
\end{proof}

For $p=q+j$, equation~\eqref{eq:row} identifies the first condition with $f_1(x)=\cdots=f_j(x)=0$. The polynomial normalization of Lemma~\ref{lem:normal} holds over all these rings, so this proves Theorem~\ref{thm:flag}(iii).

\begin{corollary}[Sharp thickness for the block problem]\label{cor:sharp}
For arbitrary $m\times m$ error blocks in \eqref{eq:remove}, thickness $m$ on the single plane $h=\eps d$ detects whether the block is zero. No smaller positive thickness suffices, even if one uses every deformation of every constant plane.
\end{corollary}
\begin{proof}
At $p=m$ the substitution $\eta\mapsto-\eps$ in the last quotient identifies $\mathcal L_R$ with the target as an $R$-module, proving necessity for arbitrary blocks. For $m\ge2$ the nonzero block $\xi^{m-1}\eta^{m-1}$ over $K$ passes every test of thickness $m-1$ by Theorem~\ref{thm:thick}.
\end{proof}

\begin{remark}
The argument only uses the fact that $\mu^p=0$ on the two exceptional charts. It does not divide by any binomial coefficient. The thickness statement thus gives the same ideals in all characteristics. The case of a fixed plane over the original field would by itself give no information about any of these prefix ideals beyond $J_0$.
\end{remark}

\begin{example}[The obstruction for a double point]
For Example~\ref{ex:double} take $m=4$. The row polynomial and its image on the detecting plane, where $\eta=-\eps$, are
\begin{align*}
     g(\eta)&=x^2\eta^2+(x-x^2)\eta^3\pmod{\eta^4},\\
     \xi^3g(-\eps)&=\xi^3\bigl(x^2\eps^2-(x-x^2)\eps^3\bigr)\pmod{\eps^4}.
\end{align*}
At thickness three this obstruction has coefficient ideal $(x^2)$. At thickness four the ideal becomes $(x^2,x-x^2)=(x)$. In particular the latter test fails on $x=u$ in $K[u]/(u^2)$ because $u\xi^3\eps^3$ survives. Figure~\ref{fig:flag} shows the successive conditions.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\foreach \xx/\lev/\ideal/\sch in {0/1/0/{\Aff^1},3.4/2/0/{\Aff^1},6.8/3/{(x^2)}/{V(x^2)},10.2/4/{(x)}/{V(x)}} {
\node at (\xx,1.12) {$p=\lev$};
\node[draw=teal!75!black,fill=teal!4,rounded corners,minimum width=2.7cm,minimum height=0.8cm] at (\xx,0) {$\sch$};
\node at (\xx,-.88) {$\ideal$};
}
\foreach \xx in {0,3.4,6.8} {\draw[<-,thick] (\xx+1.4,0)--(\xx+2,0);}
\end{tikzpicture}
\caption{Example~\ref{ex:double} on $h=\eps d$. The first line gives the thickness, the second the parameter scheme and the last its defining ideal.}
\label{fig:flag}
\end{figure}

\subsection{How many triples have the same pencils?}

The main construction uses a single row. The full $m$ by $m$ error block also gives families of pairwise inequivalent triples. Write $T(E_0)$ for the triple with $S,T$ error block $E_0$ in the third slice of the model, using the identification with $\mathcal L_K$.

\begin{proposition}\label{prop:many}
The blocks for which $T(E_0)$ agrees with the model on all constant planes over all field extensions form exactly the subspace
\[
                     (\xi,\eta)^m\ \subseteq\ \mathcal L_K,
            \qquad \dim_K(\xi,\eta)^m=\frac{m(m-1)}2.
\]
More generally for $1\le p<m$ there is an affine-linear family of dimension $m-p-1$ of pairwise inequivalent triples agreeing with the model through thickness $p$. Inequivalence holds over every extension field.
\end{proposition}

\begin{proof}
Apply Proposition~\ref{prop:charts} to the plane $l=\lambda h$ over $K(\lambda)$ for an indeterminate $\lambda$. The quotient sets $\xi=\lambda\eta$ with $\eta^m=0$. Thus each coefficient of $\eta^d$ for $d<m$ in $E_0(\lambda\eta,\eta)$ must vanish identically in $\lambda$. This kills every monomial coefficient below total degree $m$.

For sufficiency more generally take a linear combination of monomials $\xi^i\eta^j$ with $i+j\ge m+p-1$. In the second chart, substituting $\xi=\lambda\eta-\mu$, a term with fewer than $p$ factors of $\mu$ has $\eta$-degree at least $m$. The other terms vanish when $\mu^p=0$. The third chart is symmetric and the first chart imposes no restriction. The chart argument of Theorem~\ref{thm:thick} now gives agreement through thickness $p$. Taking $p=1$ proves the first statement, with dimension obtained by counting monomials.

For the last assertion use the homogeneous part of degree $m+p-1$. Its $m-p$ monomials have $\xi$ exponents $p,\ldots,m-1$. Set the coefficient of $\xi^p\eta^{m-1}$ equal to one and let the other coefficients vary freely. Any equivalence of full triples must fix $I_r,D$, hence is conjugation by a centralizer unit. By the block description of the centralizer, its effect on the error is multiplication by a unit in $K[\xi]/(\xi^m)$ times a unit in $K[\eta]/(\eta^m)$. Such multiplication scales the lowest homogeneous part by a single nonzero scalar. The coefficient fixed to one forces this scalar to be one, proving the assertion after any field extension.
\end{proof}

For instance, with $m=3$ all blocks $\xi\eta^2+t\xi^2\eta$ give equivalent restrictions on every constant plane. Distinct values of $t$ give inequivalent triples. In this example the variation already occurs in the block itself, without the branching program.

\section{Nested orbit closures on a cyclic chart}\label{sec:orbits}

We now recover the same flag by intersecting orbit closures with the family of triples. Use the open set of triples with invertible first matrix $A$. Its coordinates are
\[
             (A,X,Y)=(A,A^{-1}B,A^{-1}C).
\]
The action $(U,V)$ carries these to $(UAV^{-1},VXV^{-1},VYV^{-1})$. After fixing the first matrix to be $I_r$, there remains simultaneous conjugation. For the triples of Lemma~\ref{lem:normal}, it remains to describe the centralizer of $D$ acting on the row $g$.

\subsection{Rows and orbits}

Let $E(g)$ denote the matrix in \eqref{eq:normal} whose only possibly nonzero block is $eg$. For $0\le j\le b$ put
\[
    V_j=(\eta^{q+j})\ \subseteq\ K[\eta]/(\eta^m).
\]
Here and below $V_b=0$. Define $W_j$ as the closure of the orbit of
\[
        (I_r,D,P+E(\eta^{q+j})),
\]
where we take the zero row at $j=b$.

\begin{lemma}\label{lem:row}
Over any extension field of $K$ the rows of $V_j\setminus V_{j+1}$ for $j<b$ give a single orbit under the centralizer of $D$, with different strata giving different orbits. The zero row gives one more orbit.
\end{lemma}

\begin{proof}
A matrix commuting with $D$ is determined by its value on a cyclic vector. Hence the centralizer algebra is $K[D]$, and its unit group is a product of independent block unit groups by the Chinese remainder theorem. All these units preserve $P$. On $S$ an invertible polynomial in $N$ acts on $e$ by its nonzero constant coefficient. On $T$ invertible polynomials in $N$, acting on the right on rows, give multiplication by every unit of $K[\eta]/(\eta^m)$. This multiplication and its inverse preserve the first nonzero position. Over a field a nonzero row is a power of $\eta$ times a unit, proving transitivity and separation.
\end{proof}

Over the algebraic closure the indicated stratum is dense in the affine space $V_j$. Thus $W_j$ contains $W_{j+1}$, and the family lies in the indicated $b+1$ possible orbits. To identify their closures scheme-theoretically and prove strict nesting we describe their local equations.

\subsection{Coordinates and smoothness}

For a fixed column $v$ write
\[
               F_v(X)=[v,Xv,\ldots,X^{r-1}v].
\]
Consider the open condition $\det F_v(X)\ne0$. Fix a cyclic vector $w$ of $D$ over $K$, which exists by the block description. The scheme on this open set obtained by imposing $\chi_X=\chi$ is isomorphic to
\[
                   \mathcal F_v=\{F\in\GL_r:F e_1=v\}.
\]
Indeed the inverse to $X\mapsto F_v(X)$ is $F\mapsto F\,D_\chi F^{-1}$ where $D_\chi=F_w(D)^{-1}D F_w(D)$. In this convention the first $r-1$ columns of $D_\chi$ are the second through last standard columns. Cayley--Hamilton determines the last column over any ring. Thus the two maps are inverse morphisms. In particular $\mathcal F_v$ is an open subset of an affine space of dimension $r(r-1)$ when $v\ne0$.

Put $G=F_v(X)F_w(D)^{-1}$ on this fixed-characteristic-polynomial scheme. Then $X=GDG^{-1}$ and we may use $Y'=G^{-1}YG$ for the remaining matrix coordinate.

\begin{proposition}\label{prop:chart}
On the open set where $A$ and $F_v(X)$ are invertible, the orbit closure $W_j$ is contained in $\chi_X=\chi$ and in the resulting coordinates equals
\begin{equation}\label{eq:product}
        \GL_r \times \mathcal F_v \times
             \{P+E(g):g\in V_j\}.
\end{equation}
It is smooth there, of dimension $2r^2-r+b-j$.
\end{proposition}

\begin{proof}
The characteristic coefficients are regular on this open set and constant on the orbit. Work first over an algebraic closure. The part of the orbit on the chart is the indicated product with the row space replaced by its dense stratum from Lemma~\ref{lem:row}. Indeed, the choices of $G$ identifying $X$ with $D$ differ by the centralizer of $D$. The first slice can be varied independently by the left multiplier. Conversely every such point is obtained by these operations. Intersecting the closure with this open set gives the closure there of the displayed orbit part. The product in \eqref{eq:product} is closed in the chart with $\chi_X=\chi$ and smooth, hence reduced. The geometric orbit closure is reduced, so equality of its underlying closed set with that product gives equality of schemes. Faithful flatness of field extension gives the assertion over $K$. The dimension follows by addition.
\end{proof}

Take $v=w$. On the normalized family the frame coordinate is fixed and $G=I_r$. It follows from \eqref{eq:product} that the equations cutting out $W_j$ on the family are precisely the vanishing of the first $q+j$ row entries. In particular the inclusions of the $W_j$ are strict. The entries generate $J_j$ by Lemma~\ref{lem:normal}.

For clarity, the use of parameter-dependent operations here is valid scheme-theoretically. Each orbit closure is stable under the group action as a closed subscheme. After passage to the algebraic closure this follows since the product of the group and the closure is reduced and the action sends all its geometric points into the closure. The factorization descends. Acting by any pair of matrices over a parameter algebra thus preserves factorization through $W_j$ in both directions. Applying this over the two quotient rings by the respective pullback ideals proves their equality. Smoothness at the original points follows by the corresponding group automorphisms over the residue fields. This finishes Theorem~\ref{thm:flag}.

\begin{corollary}\label{cor:tangent}
At any rational parameter $x\in Z_j(K)$ the inverse image of the tangent space of $W_j$ under the linear part of $\Phi$ is
\[
        \{v\in K^n: df_i(x)v=0\text{ for }1\le i\le j\}.
\]
The same space is obtained by testing strict equivalence on \eqref{eq:detector} with parameter $x+\delta v$ over $K[\delta]/(\delta^2)$.
\end{corollary}
\begin{proof}
Both descriptions compute the dual-number points of the same inverse image scheme, with reduction $x$. Explicitly $f_i(x+\delta v)=f_i(x)+\delta df_i(x)v$.
\end{proof}

Here $\delta$ measures the tangent to the parameter scheme and $\eps$ measures the motion of the plane. Replacing both by a single dual number need not give the same test, as the double point in Example~\ref{ex:double} illustrates.

\section{The cyclic chart for the two rank cones}\label{sec:ranks}

\subsection{The commutation equation}

Call a matrix cyclic when it has a cyclic vector after extension to an algebraic closure. This is an open condition. On the charts below we can choose a vector after extending the field as needed.

\begin{lemma}\label{lem:finite}
Over an algebraically closed field suppose $(A,B,C)$ lies in the affine span of a finite Segre scheme $Z$ of length at most $r$ and $A$ is invertible. Then $Z$ has length $r$. Moreover $X=A^{-1}B$ and $Y=A^{-1}C$ are multiplication matrices in the coordinate algebra of $Z$, in the same basis.
\end{lemma}

\begin{proof}
Write $\mathcal D=H^0(Z,\mathcal O_Z)$. This is a product of Artinian local algebras. Trivialize each of the three restricted coordinate line bundles. Let $a_0,d_0,c_0$ be the first set of coordinate sections and $u_i,v_j$ the other two sets, now viewed as elements of $\mathcal D$. A linear functional on the image of the restriction of Segre linear forms extends to a functional $\theta$ on $\mathcal D$. The span condition therefore gives
\begin{equation}\label{eq:mult}
 A_{ij}=\theta(u_i a_0 v_j),\qquad
 B_{ij}=\theta(u_i d_0 v_j),\qquad
 C_{ij}=\theta(u_i c_0 v_j).
\end{equation}
As a map on columns $A$ factors through $\mathcal D$ via the $v_j$, multiplication by $a_0$, and evaluation against the $u_i$ using $\theta$. Invertibility forces dimension $r$, both lists to be bases, and $a_0$ to be a unit. In the $v_j$ basis the multiplication matrices by $d_0/a_0$ and $c_0/a_0$ then satisfy $B=AX$ and $C=AY$ as claimed.
\end{proof}

\begin{proposition}\label{prop:comm}
On the open set where $A$ is invertible and $X$ is cyclic, both reduced rank cones $\Bord_r,\Cact_r$ are defined scheme-theoretically by
\[
                               [X,Y]=0 .
\]
This scheme is smooth of dimension $2r^2+r$ and the chart equations work in every characteristic.
\end{proposition}

\begin{proof}
The ordinary cone is contained in the cactus cone because distinct simple tensors up to scalar have a reduced finite spanning scheme, after combining any proportional terms. Lemma~\ref{lem:finite} proves the commutation equation on the locus of actual spans. It passes to the closure in the open set.

Conversely, over an algebraic closure, if $[X,Y]=0$ and $X$ is cyclic then $Y=p(X)$ for a polynomial $p$ of degree less than $r$. Choose a diagonal matrix $X_1$ with distinct diagonal entries and vary $X_t=(1-t)X+tX_1$. The discriminant of the characteristic polynomial is nonzero at $t=1$, so on a dense open set $X_t$ is diagonalizable with simple spectrum. The triple
\[
                         (A,AX_t,Ap(X_t))
\]
then becomes diagonal by simultaneous left and right operations. It is a sum of at most $r$ simple tensors. Specialization to $t=0$ gives the required border rank bound.

On any cyclic-frame open, $Y$ satisfying the commutation equations over a ring is uniquely recovered from $Yv$. Indeed $YX^iv=X^iYv$, and $F_v(X)^{-1}Yv$ gives the coefficients of $p$ in the powers of $X$. Conversely every choice of the $r$ coefficients works. This gives an isomorphism with the product of the open set of $(A,X)$ and affine $r$-space, including over nonreduced bases. The equations therefore give a smooth reduced scheme. Equality of geometric points proves the claim for both reduced cones.
\end{proof}

\subsection{Application to the family}

In \eqref{eq:normal} the only possibly nonzero block of the commutator is
\[
                  [D,P+E]_{ST}=-e gD_T=-e F.
\]
Thus both pullback ideals equal $J_b$ by Proposition~\ref{prop:comm}. The same invariance argument as for the orbit closures applies since simultaneous left and right changes preserve the Segre variety and spans of finite schemes. This gives the first assertion of Theorem~\ref{thm:terminal}, including smoothness.

Every matrix slice of a tensor in the span of a length-$s$ scheme has rank at most $s$, by the factorization in \eqref{eq:mult}, with the same proof for any length. This bound is closed and applies also to limits. Our invertible first slice yields a lower bound of $r$. On the terminal scheme the model has border rank $r$. Elsewhere the commutator excludes membership in $\Cact_r$. The error in \eqref{eq:normal} adds just one simple tensor when nonzero. Adding that fixed tensor to a degeneration of the model proves the upper bound $r+1$ for ordinary border rank.

In contrast, an actual sum of $r$ simple tensors with invertible first slice has diagonalizable $A^{-1}B$. Indeed the two lists of matrix-factor vectors must be bases and all first-slice scalars must be nonzero. Using those bases makes all three matrices diagonal. The matrix $D$ has a nontrivial nilpotent block of size $m\ge2$. This proves the claimed strict lower bound for ordinary rank on the solution scheme. We address actual cactus rank next.

\section{A unique spanning scheme over the cyclic chart}\label{sec:span}

We give the incidence statement for the entire commuting chart of Proposition~\ref{prop:comm}. Its relative form is useful because a pointwise uniqueness assertion over fields alone does not determine the scheme structure of a family.

\subsection{The span convention}

Write $\Sigma_R=\Proj^2_R\times\Proj^{r-1}_R\times\Proj^{r-1}_R$ and $\mathcal L=\mathcal O_{\Sigma_R}(1,1,1)$. We view a tensor as a functional on the free module of Segre linear forms $H^0(\Sigma_R,\mathcal L)$ in the indicated bases. For a closed finite locally free subscheme $Z\subseteq\Sigma_R$ of rank $r$ consider
\[
             \rho_Z:H^0(\Sigma_R,\mathcal L)\longrightarrow H^0(Z,\mathcal L|_Z).
\]
We say the tensor belongs to its span if locally on the base the functional is the composite of $\rho_Z$ with an $R$-linear functional on its target. This condition persists under arbitrary base change, using finiteness of $Z$ and the standard monomial basis on the product of projective spaces. Another convention asks the functional to annihilate the kernel of restriction after every base change. In our setting these agree.

\begin{lemma}\label{lem:local}
For an invertible first slice, either condition forces $\rho_Z$ to be surjective and implies the other. After localization at any prime of $R$ we can write \eqref{eq:mult} with $\mathcal D$ finite free of rank $r$ over the local ring, both lists bases and $a_0$ a unit. In particular $X$ and $Y$ commute over $R$.
\end{lemma}

\begin{proof}
Factorization implies the universal kernel condition. For the converse, work at a local ring of the base. The coordinate algebra $\mathcal D$ of $Z$ is semilocal since it is finite over that local ring. An invertible module on it is free of rank one. Choose generators simultaneously in the finitely many residue fields by the Chinese remainder theorem and apply Nakayama's lemma at every maximal ideal. We may thus trivialize the three line bundles.

Pass to the residue field of the base. The universal kernel condition gives a linear functional on the image there, which extends to the full target by vector-space linear algebra. The factorization argument in Lemma~\ref{lem:finite} applies over this field as well. The two coordinate lists are bases and $a_0$ is a unit on the fiber. They lift to bases and a unit over the local ring by invertibility of their determinants, using the multiplication matrix for $a_0$. Now the elements $u_i a_0v_j$ span $\mathcal D$, since one can expand $1$ in the $v_j$ basis and the $u_i a_0$ form a basis. Consequently $\rho_Z$ is onto. The kernel condition over the local ring gives the required factorization. Formula \eqref{eq:mult} again implies that $X,Y$ are multiplication matrices. This proves commutation locally at each prime and hence globally.
\end{proof}

\subsection{Existence and uniqueness}

\begin{theorem}\label{thm:inc}
On the open set of triples with invertible first slice and cyclic $X=A^{-1}B$, the functor of embedded length-$r$ finite locally free Segre schemes spanning the triple is represented over the chart by the closed subscheme $[X,Y]=0$. Over this subscheme the abstract universal finite scheme is
\[
                        \Spec\bigl(\mathcal O[z]/(\chi_X(z))\bigr),
\]
where $\mathcal O$ denotes the structure sheaf of the commuting chart.
\end{theorem}

\begin{proof}
Necessity holds by Lemma~\ref{lem:local}. Multiplying on the left by $A^{-1}$ induces a compatible automorphism of the Segre product, so we can work with $(I_r,X,Y)$. Work locally on the base where $X$ has a cyclic vector $w$. These neighborhoods cover. Indeed over a residue field a matrix cyclic over the algebraic closure has minimal polynomial of degree $r$ since independence of powers is unchanged by extension. Rational canonical form gives a cyclic vector over the residue field itself. Lift its entries locally and invert the determinant of the frame.

Assume $[X,Y]=0$ and let $Y=p(X)$ on this open set, with $\deg p<r$. Write $\alg=R[z]/(\chi_X)$. The isomorphism
\[
                    \alg\longrightarrow R^r,\qquad f\longmapsto f(X)w
\]
intertwines multiplication by $z$ with $X$. Let $v_j$ be the inverse images of the standard basis columns. Define $\theta_0:\alg\to R$ by taking the coefficient of $z^{r-1}$ in the degree-$<r$ remainder. The multiplication pairing
\[
                        (u,v)\longmapsto\theta_0(uv)
\]
is perfect. In the ordered power basis its matrix has zeros before the antidiagonal and ones along the antidiagonal. Choose $u_i$ dual to $v_j$ for this pairing.

Define a map from $\Spec\alg$ to $\Sigma_R$ by the three coordinate lists
\begin{equation}\label{eq:lists}
     (1,z,p(z)),\qquad (u_1,\ldots,u_r),\qquad (v_1,\ldots,v_r).
\end{equation}
Each list generates the unit ideal. The first projection embeds in the affine first-coordinate chart because $z$ generates $\alg$. The graph into the product with the other two projective factors is a closed immersion there by separatedness. The resulting immersion is closed in the full product since the source is finite over $R$ and the target is separated over $R$, so the map is proper. The products of the coordinate lists evaluated by $\theta_0$ give precisely $I_r,X,Y$ by definition of the bases. This proves existence.

For uniqueness consider any such scheme and localize again as in Lemma~\ref{lem:local}. Absorb the unit $a_0$ into the first trivialization, so the first coordinates are $(1,z',p')$ in the coordinate algebra $\mathcal D$. Let $\psi:R^r\to\mathcal D$ denote the basis isomorphism given by the third list. Then
\[
             \psi X=z'\psi,\qquad \psi Y=p'\psi .
\]
The elements $(z')^i\psi(w)$ for $0\le i<r$ form a basis. Thus multiplication by $\psi(w)$ is onto and $\psi(w)$ is a unit. It follows that the powers of $z'$ themselves form a basis. Cayley--Hamilton gives $\chi_X(z')=0$, so $z\mapsto z'$ identifies $\alg$ canonically with $\mathcal D$. Also $p'=p(z')$ by applying the multiplication operators to $1$.

Under this identification the third list differs from the one in \eqref{eq:lists} by multiplication by a single unit $v$. This follows either by evaluating at $w$ or by observing that a module automorphism commuting with $z$ is multiplication by a unit. The functional $\theta$ in \eqref{eq:mult} now has perfect multiplication pairing since the first matrix is $I_r$. By perfection of $\theta_0$ there is an element $t$ with $\theta(\cdot)=\theta_0(t\,\cdot)$, and perfection of $\theta$ implies $t$ is a unit. Duality forces the second list to be the one in \eqref{eq:lists} multiplied by $(tv)^{-1}$. These changes leave both projective maps unchanged. The closed subscheme is therefore unique.

The coordinate $z'$ is intrinsically the ratio of the second and first sections of the first factor. Thus the identifications with the displayed abstract scheme agree on overlaps. Uniqueness gives gluing of the embedded schemes and compatibility with arbitrary base change. This proves the functorial assertion.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:terminal}]
Pull back Theorem~\ref{thm:inc} along the family. The commutator ideal is $J_b$ and $\chi_X=\chi$ throughout by Lemma~\ref{lem:normal}. Thus the abstract spanning scheme is
\[
                       Z_b\times_K\Spec K[z]/(\chi(z)).
\]
The factor $z^m$ in \eqref{eq:chi} gives a direct factor $K[z]/(z^m)$ by coprimality, which is nonreduced since $m\ge2$. This gives cactus rank $r$ on the solution set. Away from it take the union of the length-$r$ model scheme with the point corresponding to the nonzero simple error tensor. This point has first-factor coordinates $[0:0:1]$ and is disjoint from the model scheme by \eqref{eq:lists}. Their union has length $r+1$ and spans the sum. The lower bound follows from the border cactus rank calculation.
\end{proof}

\section{Two rigidity statements}

\subsection{Split diagonal models}

The two nontrivial Jordan blocks serve different purposes. They allow the errors to be removed on constant planes, and they give the two nilpotent variables of the obstruction calculation. For comparison the following model does not admit any such family of inequivalent triples.

\begin{proposition}\label{prop:diag}
Let $D_0=\diag(\lambda_1,\ldots,\lambda_r)$ have distinct entries in $K$ and $P_0=\diag(\nu_1,\ldots,\nu_r)$. Over any commutative $K$-algebra $R$, a triple whose pencil on each constant $K$-plane is strictly equivalent to that of $(I_r,D_0,P_0)$ is itself strictly equivalent to this model. It suffices to use the plane $c=0$ and the $r$ planes $a+\lambda_i d+\nu_i c=0$.
\end{proposition}

\begin{proof}
The first comparison puts the triple in the form $(I_r,D_0,Y)$. On plane $i$ the model has common right kernel $Re_i$, since all differences $\lambda_j-\lambda_i$ for $j\ne i$ are units. The equivalence transports this column to a unimodular column killed by both $D_0-\lambda_i I_r$ and $Y-\nu_i I_r$. The first kernel is $Re_i$. Its unimodular column is a unit multiple of $e_i$. Hence $Ye_i=\nu_i e_i$ for every $i$, as required.
\end{proof}

\subsection{Dependence on the plane}

\begin{proposition}
If two triples over $K$ admit a pair of equivalence matrices depending regularly on the plane over the whole Grassmannian $\mathrm{Gr}(2,3)$, then the triples are strictly equivalent.
\end{proposition}

\begin{proof}
The Grassmannian is a projective plane. Its global regular functions are constant, so the matrix entries of the two regular maps to $\GL_r$ are constant. Using the coordinate planes with this common pair identifies all three coefficients.
\end{proof}

Consequently the equivalences provided by Theorem~\ref{thm:flag} away from $Z_b$ cannot be selected by a single regular pair on the Grassmannian. The sharp thickness bound in Corollary~\ref{cor:sharp} is specific to the block problem. It would be interesting to determine which other triples are distinguished by a finite order of motion of a plane, and whether an order bound depending only on matrix size exists whenever such a distinction is possible.

\section*{Author disclosure}
AI systems generated most of the text and contributed substantially to the mathematics, including the constructions, proofs, literature search and informal checks. The arguments have not been formally verified.

\end{document}